\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[textwidth=138mm,textheight=215mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\re}{Re}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\etag}{\eta^{\mathrm g}}
\newcommand{\chig}{\chi^{\mathrm g}}
\newcommand{\etas}{\eta_*}
\newcommand{\T}{\mathsf{T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\title[Sharp universal incompatibility]{Sharp universal incompatibility of three four-outcome quantum measurements}
\author{David Ganz}
\date{December 2026}

\begin{document}

\begin{abstract}
Designolle and Farkas constructed a triple of four-outcome quantum measurements in dimension eight with generalized compatibility visibility $(1+\cos(\pi/9))/3\approx 0.6466$, and gave high-precision numerical evidence that no triple of four-outcome measurements is more incompatible. We prove this. The value $(1+\cos(\pi/9))/3$ is the exact minimum of the generalized visibility over all triples of four-outcome positive operator-valued measures on finite-dimensional Hilbert spaces, with no restriction on the dimension. The lower bound is an explicit universal parent measurement, given by an exact sum-of-squares certificate over the field $\Q(\cos(\pi/9))$ at the third level of the universal hierarchy. A separate rational certificate bounds the second level by $0.640371$, so level three is the first exact level. We then characterize equality: a triple attains the minimum if and only if it has a nonzero common reducing subspace on which it restricts to a three-fold unbiased projective triple. Consequently the minimum is attained exactly in the dimensions $d\geq 8$, and in dimension eight it is attained by uncountably many pairwise inequivalent triples.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{The problem}
Two or more quantum measurements are \emph{compatible} if they are marginals of one joint measurement, and incompatible otherwise. Incompatibility is the resource behind steering and Bell nonlocality, and it is natural to ask how incompatible a set of measurements can be. A standard way to quantify this is by noise robustness: how much noise must be mixed into the measurements before a joint measurement exists \cite{Haapasalo,HKR,DFK}.

We use the most permissive noise model, the \emph{generalized} one of Designolle, Farkas and Kaniewski \cite{DFK}, in which the noise may be an arbitrary measurement. Throughout, $H\neq 0$ is a finite-dimensional complex Hilbert space, settings are $x\in\{1,2,3\}$, outcomes are $a\in[4]=\{0,1,2,3\}$, and a \emph{triple} is a family $A=(A_{a|x})$ of positive semidefinite operators on $H$ with $\sum_a A_{a|x}=I$ for each $x$. A \emph{parent} is a family $G=(G_s)$ of positive semidefinite operators indexed by strings $s=(s_1,s_2,s_3)\in[4]^3$, with $\sum_s G_s=I$. Its marginals are
\[
  M_{a|x}(G)=\sum_{s\,:\,s_x=a}G_s .
\]
\begin{definition}\label{def:visibility}
The \emph{generalized visibility} $\etag(A)$ of a triple $A$ is the largest $\eta$ for which some parent $G$ satisfies
\begin{equation}\label{eq:visibility}
  M_{a|x}(G)\succeq \eta A_{a|x}\qquad\text{for all } x\in\{1,2,3\},\ a\in[4].
\end{equation}
\end{definition}
The maximum exists because parents form a compact set, and summing \eqref{eq:visibility} over $a$ gives $\eta\le 1$. For $\eta<1$ the operators $(M_{a|x}(G)-\eta A_{a|x})/(1-\eta)$ form a measurement for each $x$, so \eqref{eq:visibility} says that the mixture of $A$ with weight $\eta$ and some noise triple with weight $1-\eta$ is compatible. A triple is compatible exactly when $\etag(A)=1$, and smaller values mean more incompatibility. The quantity studied here is the universal minimum
\[
  \chig_3(4)=\inf_A \etag(A),
\]
taken over all triples of four-outcome measurements \emph{and over all dimensions} $\dim H\ge 1$.

\subsection{Results}
Put
\[
  c=\cos(\pi/9),\qquad \etas=\frac{1+c}{3}=0.646564206928636\ldots
\]
Designolle and Farkas \cite{DF} introduced $k$-fold unbiased measurements and constructed, from a real Hadamard matrix and a Clifford algebra, a projective triple in dimension eight with $\etag=\etas$; hence $\chig_3(4)\le\etas$. They also computed the third level of the universal sum-of-squares hierarchy of \cite{Designolle} numerically and found agreement with $\etas$ to about $3\times 10^{-25}$, noting that the computation is not an analytical proof because no exact certificate could be extracted. Our first result supplies the proof.

\begin{theorem}[Universal minimum]\label{thm:main}
Every triple of four-outcome measurements on a finite-dimensional Hilbert space satisfies $\etag(A)\ge\etas$. Consequently
\[
  \chig_3(4)=\frac{1+\cos(\pi/9)}{3}.
\]
\end{theorem}

Write $\chig_{3,t}(4)$ for the value of level $t$ of the universal hierarchy (Definition~\ref{def:hierarchy}); these values increase with $t$ and are bounded by $\chig_3(4)$.

\begin{theorem}[Hierarchy]\label{thm:hierarchy}
$\chig_{3,3}(4)=\etas$, while $\chig_{3,2}(4)\le 640371/10^6<\etas$. Thus level three is the first level of the hierarchy that is exact.
\end{theorem}

This settles the case $(k,n)=(3,4)$ of \cite[Conjecture~10]{DF}, already at a finite level. The numerical level-two value reported in \cite{DF} is $0.64037$, so the rational bound in Theorem~\ref{thm:hierarchy} is tight to the displayed precision.

Our second main result describes all minimizers. A projective triple is \emph{three-fold unbiased} if any two projections $X,Q$ from different settings satisfy $XQX=X/4$, and any three projections $X_1,X_2,X_3$ from the three settings satisfy $X_i(X_jX_k+X_kX_j)X_i=X_i/8$ (Definition~\ref{def:tfu}); these are the algebraic 3-UMs of \cite{DF}.

\begin{theorem}[Equality]\label{thm:equality}
A triple $A$ on $H$ satisfies $\etag(A)=\etas$ if and only if there is a nonzero subspace $L\subseteq H$ that reduces all twelve effects $A_{a|x}$ and on which their restrictions form a three-fold unbiased projective triple. Moreover:
\begin{enumerate}
\item every such $L$ has dimension $4m$ with $m\ge 2$;
\item for every $d\ge 8$ there is a triple on $\C^d$ with $\etag=\etas$;
\item for every $d\le 7$ the minimum of $\etag$ over triples on $\C^d$ is attained and is strictly larger than $\etas$.
\end{enumerate}
\end{theorem}

Finally, the minimizer is far from unique, even in the smallest dimension.

\begin{theorem}[Non-uniqueness]\label{thm:family}
There is an explicit one-parameter family of projective triples $A^{(\alpha)}$ on $\C^8$, where $0\le\alpha\le\pi/2$, with visibility $\etag(A^{(\alpha)})=\etas$, containing the example of \cite{DF} at $\alpha=0$. Call two triples equivalent if they differ by a simultaneous unitary conjugation combined with relabellings of settings and outcomes. Then each equivalence class contains only finitely many members of the family. In particular there are uncountably many pairwise inequivalent minimizers on $\C^8$.
\end{theorem}

\subsection{Method}
The lower bound in Theorem~\ref{thm:main} is a \emph{universal parent}: a single noncommutative polynomial in three projections which, evaluated on one outcome from each of three projective measurements, gives a parent with visibility $\etas$, whatever the measurements and whatever the dimension. Its correctness consists of two polynomial identities in the free algebra of three four-outcome projective measurements, with positive definite Gram matrices over the cubic field $\Q(c)$ (Proposition~\ref{prop:certificate}). The identities are finite and are checked in exact arithmetic; positivity is checked by interval arithmetic at the real embedding $c=\cos(\pi/9)$. General measurements are reduced to projective ones by a Naimark dilation with one \emph{common} isometry (Lemma~\ref{lem:dilation}).

The level-two bound evaluates a hypothetical level-two parent on two concrete triples at once, the dimension-eight example and a one-dimensional deterministic triple, and combines the resulting constraints with a rational positive definite matrix (Section~\ref{sec:leveltwo}).

For the equality theorem we pass to the dual semidefinite program and use complementary slackness against the universal parent. Because the Gram matrices of the certificate are positive \emph{definite}, slackness forces the dual optimizer to be annihilated by every amplitude of the certificate. A short computation with these amplitudes shows that the dual optimizer is supported on a reducing subspace on which the three-fold unbiased relations hold (Proposition~\ref{prop:projective-equality}). The same Gram-matrix computation that gives the spectrum of the example (Lemma~\ref{lem:spectrum}) yields the converse, a short proof that rank-one blocks are impossible (Proposition~\ref{prop:rankone}), and the family of Theorem~\ref{thm:family}.

\subsection{Relation to earlier work}
Robustness-based quantifiers of incompatibility go back to \cite{Haapasalo,HKR}; the generalized visibility and its semidefinite formulation are from \cite{DFK}. The selected-sum upper bound used in Lemma~\ref{lem:trace} was introduced for depolarizing noise in \cite{DSFB} and for generalized noise in \cite{DFK}. Higher-order unbiasedness for bases is due to Farkas \cite{Farkas}; mutually unbiased measurements of arbitrary rank and their relation to Hadamard matrices were studied in \cite{FKN}; the behaviour of incompatibility under compression to subspaces in \cite{Uola}. The universal sum-of-squares method is due to Designolle \cite{Designolle}, building on noncommutative polynomial optimization \cite{PNA}. The three-fold unbiased relations, the dimension-eight example and its visibility, the rank-one obstruction, the reduced word basis for the marginal certificate, and the numerical prediction are all due to Designolle and Farkas \cite{DF}. What is new here is the exact certificate and hence Theorem~\ref{thm:main}, the strict separation of level two, the characterization of equality and of the admissible dimensions, and the family of inequivalent minimizers. We also give self-contained proofs of the two facts about three-fold unbiased triples that we use (Lemma~\ref{lem:spectrum} and Proposition~\ref{prop:rankone}).

\subsection{Organization}
Section~\ref{sec:prelim} collects elementary facts and defines the hierarchy. Section~\ref{sec:tfu} treats three-fold unbiased triples and the upper bound. Section~\ref{sec:lower} states the certificate and proves Theorem~\ref{thm:main}. Section~\ref{sec:leveltwo} proves the level-two bound. Section~\ref{sec:equality} proves Theorem~\ref{thm:equality}, and Section~\ref{sec:family} proves Theorem~\ref{thm:family}. Appendix~\ref{app:replay} describes the certificate data and every finite check, and Appendix~\ref{app:leveltwo} lists the level-two matrices.

\section{Preliminaries}\label{sec:prelim}

Operators act on finite-dimensional complex Hilbert spaces, $\succeq$ is the positive semidefinite order, and $\ip{\cdot}{\cdot}$ is linear in the second argument. A triple is \emph{projective} if all its effects are projections; then, for each $x$, the $A_{a|x}$ are mutually orthogonal projections summing to $I$. A subspace $L$ \emph{reduces} an operator if both $L$ and $L^\perp$ are invariant under it.

\subsection{Compression}
\begin{lemma}\label{lem:compression}
Let $A$ be a triple on $K$ and let $V\colon H\to K$ be an isometry. Then $V^*AV=(V^*A_{a|x}V)$ is a triple on $H$ and $\etag(V^*AV)\ge\etag(A)$. In particular, if a subspace $L\neq 0$ reduces every effect of $A$, then the restricted triple $A|_L$ satisfies $\etag(A|_L)\ge\etag(A)$.
\end{lemma}
\begin{proof}
If $G$ is a parent for $A$ with \eqref{eq:visibility}, then $(V^*G_sV)$ is a family of positive operators summing to $V^*V=I$, and $M_{a|x}(V^*GV)=V^*M_{a|x}(G)V\succeq\eta V^*A_{a|x}V$. For the last statement take $V$ to be the inclusion of $L$; reduction gives $V^*A_{a|x}V=A_{a|x}|_L$.
\end{proof}

\subsection{The selected-sum bound}
For a projective triple $P$ and a string $s$ write $S_s=P_{s_1|1}+P_{s_2|2}+P_{s_3|3}$.
\begin{lemma}[\cite{DSFB,DFK}]\label{lem:trace}
For every projective triple $P$,
\[
  \etag(P)\le\frac13\max_s\|S_s\| .
\]
\end{lemma}
\begin{proof}
Let $G$ satisfy \eqref{eq:visibility} and let $D$ be the dimension. Multiply the inequality for $(a|x)$ by $P_{a|x}$, take traces and sum over $a$ and $x$. Since $\sum_{a}\Tr P_{a|x}=D$,
\[
  3\eta D\le\sum_{x,a}\Tr\bigl(P_{a|x}M_{a|x}(G)\bigr)=\sum_s\Tr(S_sG_s)\le\max_s\|S_s\|\sum_s\Tr G_s=D\max_s\|S_s\|. \qedhere
\]
\end{proof}

\subsection{Continuity in fixed dimension}
\begin{lemma}\label{lem:continuity}
Let $A,A'$ be triples on the same space with $\|A_{a|x}-A'_{a|x}\|\le\delta$ for all $a,x$. Then
\[
  \Bigl|\frac1{\etag(A)}-\frac1{\etag(A')}\Bigr|\le 4\delta .
\]
\end{lemma}
\begin{proof}
Both visibilities are positive: the uniform parent $G_s=I/64$ has marginals $I/4\succeq A_{a|x}/4$. Let $G$ be a parent for $A$ at $\eta=\etag(A)$ and put $t=4\eta\delta$ and $G'_s=(G_s+tI/64)/(1+t)$. Then $G'$ is a parent and, using $A_{a|x}\succeq A'_{a|x}-\delta I$,
\[
 M_{a|x}(G')=\frac{M_{a|x}(G)+tI/4}{1+t}\succeq\frac{\eta A'_{a|x}-\eta\delta I+\eta\delta I}{1+t}=\frac{\eta}{1+4\eta\delta}A'_{a|x}.
\]
Hence $1/\etag(A')\le 1/\eta+4\delta$. Exchange the roles of $A$ and $A'$.
\end{proof}

\subsection{The universal hierarchy}
Let $\cA$ be the complex unital $*$-algebra generated by twelve self-adjoint elements $P_{a|x}$ subject to
\[
  P_{a|x}P_{b|x}=\delta_{ab}P_{a|x},\qquad \sum_{a}P_{a|x}=\1 .
\]
Its finite-dimensional $*$-representations are exactly the projective triples. A \emph{word of length $n$} is a product of $n$ generators; an element has \emph{degree at most $t$} if it is a linear combination of words of length at most $t$. For abstract projections $X_1,X_2,X_3$ let $\mathbf w_t(X_1,X_2,X_3)$ be the column of the $3\cdot 2^t-2$ words of length at most $t$ with no two equal adjacent letters; for example
\[
  \mathbf w_2=(\1,X_1,X_2,X_3,X_1X_2,X_1X_3,X_2X_1,X_2X_3,X_3X_1,X_3X_2)^{\T}.
\]
\begin{definition}[{\cite{Designolle}, \cite[Appendix~F]{DF}}]\label{def:hierarchy}
A number $\eta$ is \emph{feasible at level $t$} if there is a positive semidefinite matrix $X$ such that the elements
\[
  G_s=\mathbf w_t(s)^*X\,\mathbf w_t(s),\qquad \mathbf w_t(s)=\mathbf w_t(P_{s_1|1},P_{s_2|2},P_{s_3|3}),
\]
satisfy $\sum_sG_s=\1$ in $\cA$, and for every $(a|x)$ the residual $M_{a|x}(G)-\eta P_{a|x}$ is a finite sum of elements $q^*q$ with $q\in\cA$ of degree at most $t$. The level-$t$ value $\chig_{3,t}(4)$ is the supremum of the feasible $\eta$.
\end{definition}
Note that one matrix $X$ serves all strings $s$. In every representation an element $q^*q$ becomes a positive semidefinite operator. So if $\eta$ is feasible at some level, then every projective triple has a parent with visibility $\eta$; by Lemma~\ref{lem:dilation} below so does every triple. Padding $X$ with zeros shows that feasibility at level $t$ implies feasibility at level $t+1$. Therefore
\begin{equation}\label{eq:chain}
 \chig_{3,t}(4)\le\chig_{3,t+1}(4)\le\chig_3(4).
\end{equation}

\section{Three-fold unbiased triples}\label{sec:tfu}

\begin{definition}[{\cite[Eq.~(9)]{DF}}]\label{def:tfu}
A projective triple $P$ with four outcomes on a space $L\ne0$ is \emph{three-fold unbiased} if, for every string $s$, the projections $X_i=P_{s_i|i}$ satisfy, for all distinct $i,j,k$,
\begin{align}
 X_iX_jX_i&=\tfrac14X_i,\label{eq:pair}\\
 X_i(X_jX_k+X_kX_j)X_i&=\tfrac18X_i.\label{eq:tripleid}
\end{align}
\end{definition}

The next lemma turns these relations into statements about unitaries. It is the only structural fact about such triples that we need.

\begin{lemma}\label{lem:gram}
Let $X_1,X_2,X_3$ be nonzero projections on $L$, and let $V_i\colon\C^{m_i}\to L$ be isometries with $V_iV_i^*=X_i$. Put $A_{ij}=2V_i^*V_j$ for $i\ne j$, so that $A_{ji}=A_{ij}^*$.
\begin{enumerate}
\item The relations \eqref{eq:pair} hold for all $i\neq j$ if and only if $m_1=m_2=m_3$ and all $A_{ij}$ are unitary.
\item Assume \eqref{eq:pair}, and put $J=A_{12}A_{23}A_{31}$. Then \eqref{eq:tripleid} holds for one choice of $i$ if and only if it holds for all three, if and only if $J+J^*=I$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Multiplying \eqref{eq:pair} by $V_i^*$ on the left and $V_i$ on the right gives $A_{ij}A_{ij}^*=I_{m_i}$, and conversely. The same with $i,j$ exchanged gives $A_{ij}^*A_{ij}=I_{m_j}$. Both hold exactly when $m_i=m_j$ and $A_{ij}$ is unitary.

(ii) For $i=1$, compressing \eqref{eq:tripleid} by $V_1$ gives $\tfrac18(A_{12}A_{23}A_{31}+A_{13}A_{32}A_{21})=\tfrac18I$, that is $J+J^*=I$. For $i=2$ one obtains $J_2+J_2^*=I$ with $J_2=A_{23}A_{31}A_{12}=A_{12}^*JA_{12}$, and for $i=3$ the same with $J_3=A_{31}A_{12}A_{23}=A_{31}JA_{31}^*$. These are unitary conjugates of $J$, so the three conditions are equivalent.
\end{proof}

\begin{lemma}[Spectrum of selected sums]\label{lem:spectrum}
Let $P$ be three-fold unbiased on $L$. Then all twelve projections have the same rank $m$, $\dim L=4m$, and for every string $s$ the operator $S_s$ has eigenvalues
\[
  1+\cos\frac{\pi}{9},\qquad 1+\cos\frac{5\pi}{9},\qquad 1+\cos\frac{7\pi}{9},\qquad 0,
\]
each with multiplicity $m$. In particular $\|S_s\|=1+c$ and $\etag(P)\le\etas$.
\end{lemma}
\begin{proof}
Fix $s$ and use the notation of Lemma~\ref{lem:gram}. Equal ranks follow from part (i) applied to all pairs, and $\dim L=4m$ from completeness. The operator $S_s=\sum_iV_iV_i^*$ has the same nonzero eigenvalues, with multiplicities, as the Gram matrix $\Gamma=(V_i^*V_j)_{i,j}$ on $\C^{3m}$. Conjugating $\Gamma$ by the block-diagonal unitary $\mathrm{diag}(I,A_{21},A_{31})$ gives
\[
  \Gamma'=\begin{pmatrix} I& \tfrac12I&\tfrac12I\\[2pt] \tfrac12I&I&\tfrac12J\\[2pt] \tfrac12I&\tfrac12J^*&I\end{pmatrix}.
\]
By Lemma~\ref{lem:gram}, $J$ is unitary with $J+J^*=I$, so each eigenvalue $z$ of $J$ has $|z|=1$ and $\re z=\tfrac12$. On the corresponding eigenspace $\Gamma'$ acts as a $3\times3$ matrix whose characteristic polynomial in $u=t-1$ is
\[
 \det\begin{pmatrix}u&-\tfrac12&-\tfrac12\\ -\tfrac12&u&-\tfrac z2\\ -\tfrac12&-\tfrac{\bar z}2&u\end{pmatrix}
 =u^3-\tfrac34u-\tfrac14\re z=u^3-\tfrac34u-\tfrac18 .
\]
With $u=\cos\theta$ this reads $\cos3\theta=\tfrac12$, so the roots are $\cos(\pi/9)$, $\cos(5\pi/9)$ and $\cos(7\pi/9)$. They are distinct and larger than $-1$. Hence $\Gamma$ is invertible with the three stated nonzero eigenvalues, each of multiplicity $m$, and $S_s$ has in addition the eigenvalue $0$ with multiplicity $4m-3m$. The last claim is Lemma~\ref{lem:trace}.
\end{proof}

The statement of Lemma~\ref{lem:spectrum} is due to Designolle and Farkas \cite[Section~IV]{DF}; we have included a proof because the same computation is reused below.

\subsection{The Hadamard--Clifford example}\label{sec:example}
We recall the four-outcome example of \cite[Theorem~7]{DF}. Let
\[
 h=\begin{pmatrix}1&1&1&1\\1&-1&1&-1\\1&1&-1&-1\\1&-1&-1&1\end{pmatrix},\qquad
 (E_0,E_1,E_2,E_3)=(I,\ i\sigma_x,\ -i\sigma_y,\ i\sigma_z),
\]
with the Pauli matrices $\sigma_x,\sigma_y,\sigma_z$. Then $h^{\T}h=4I$, each $E_j$ is unitary, and $E_jE_k^*$ is skew-adjoint for $j\ne k$. On $\C^4\otimes\C^2$ define isometries $\C^2\to\C^8$ by
\[
 V_a\xi=|a\rangle\otimes\xi,\qquad
 U_b\xi=\tfrac12\sum_jh_{jb}|j\rangle\otimes\xi,\qquad
 T_d\xi=\tfrac12\sum_jh_{jd}|j\rangle\otimes E_j\xi ,
\]
and let $P_{a|1}=V_aV_a^*$, $P_{b|2}=U_bU_b^*$, $P_{d|3}=T_dT_d^*$. Orthogonality and completeness within each setting follow from $h^{\T}h=4I$ and unitarity of the $E_j$.

\begin{proposition}[\cite{DF}]\label{prop:example}
This triple is three-fold unbiased. Hence $\etag\le\etas$ for it, and $\chig_3(4)\le\etas$.
\end{proposition}
\begin{proof}
Fix a string $(a,b,d)$. Then $A_{12}=2V_a^*U_b=h_{ab}I$ and $A_{13}=2V_a^*T_d=h_{ad}E_a$ are unitary, and
\[
  A_{23}=2U_b^*T_d=\tfrac12\sum_jh_{jb}h_{jd}E_j .
\]
In $A_{23}A_{23}^*=\tfrac14\sum_{j,k}h_{jb}h_{jd}h_{kb}h_{kd}E_jE_k^*$ the terms with $j\ne k$ cancel in pairs because $E_jE_k^*+E_kE_j^*=0$, and the diagonal terms sum to $I$. So $A_{23}$ is unitary and \eqref{eq:pair} holds by Lemma~\ref{lem:gram}(i). Next
\[
 J=A_{12}A_{23}A_{31}=\tfrac12\sum_jh_{ab}h_{jb}h_{jd}h_{ad}\,E_jE_a^* .
\]
The term $j=a$ equals $\tfrac12I$ and every other term is skew-adjoint, so $J+J^*=I$, and \eqref{eq:tripleid} holds by Lemma~\ref{lem:gram}(ii). The bound is Lemma~\ref{lem:spectrum}.
\end{proof}

\subsection{No rank-one triples}
The following is the four-outcome case of the rank-one no-go theorem \cite[Theorem~4]{DF}. We give a short direct proof.

\begin{proposition}\label{prop:rankone}
There is no three-fold unbiased triple with four outcomes on $\C^4$. Equivalently, the common rank $m$ in Lemma~\ref{lem:spectrum} is at least $2$.
\end{proposition}
\begin{proof}
Suppose $m=1$. Then the three measurements are given by orthonormal bases $(v_a)$, $(u_b)$, $(t_d)$ of $\C^4$. By Lemma~\ref{lem:gram} the numbers $\alpha_{ab}=2\ip{v_a}{u_b}$, $\beta_{bd}=2\ip{u_b}{t_d}$ and $\gamma_{da}=2\ip{t_d}{v_a}$ have modulus one, and $J_{abd}=\alpha_{ab}\beta_{bd}\gamma_{da}$ satisfies $J_{abd}+\overline{J_{abd}}=1$. Hence $J_{abd}\in\{\omega,\omega^{-1}\}$ with $\omega=e^{i\pi/3}$. Fix $d$. For all $a,b$,
\[
  \alpha'_{ab}:=\frac{\alpha_{ab}\,\alpha_{00}}{\alpha_{a0}\,\alpha_{0b}}=\frac{J_{abd}\,J_{00d}}{J_{a0d}\,J_{0bd}},
\]
since the factors $\beta$ and $\gamma$ cancel. The right-hand side is $\omega^e$ with $e$ even, hence a cube root of unity. Now let $b\neq0$. Expanding in the basis $(v_a)$,
\[
 0=\ip{u_0}{u_b}=\tfrac14\sum_a\overline{\alpha_{a0}}\,\alpha_{ab}
 \qquad\Longrightarrow\qquad
 0=\frac{\alpha_{00}}{\alpha_{0b}}\sum_a\frac{\alpha_{ab}}{\alpha_{a0}}=\sum_{a\in[4]}\alpha'_{ab}.
\]
So four cube roots of unity sum to zero. If $n_0,n_1,n_2$ of them equal $1,\zeta,\zeta^2$ with $\zeta=e^{2\pi i/3}$, then $(n_0-n_2)+(n_1-n_2)\zeta=0$, and since $1,\zeta$ are linearly independent over $\Q$ we get $n_0=n_1=n_2$. This contradicts $n_0+n_1+n_2=4$.
\end{proof}

\section{The universal parent}\label{sec:lower}

\subsection{The certificate}
Let $h=c^2-\tfrac14$. For a string $s$ write $X_i=P_{s_i|i}\in\cA$, and for distinct $i,j,k$ put
\begin{equation}\label{eq:amplitudes}
 f_i=hX_i+cX_i(X_j+X_k)+X_i(X_jX_k+X_kX_j),\qquad e_{ij}=X_iX_jX_i-\tfrac14X_i .
\end{equation}
Let $p(s)=(f_1,f_2,f_3,e_{12},e_{13},e_{21},e_{23},e_{31},e_{32})^{\T}$. For the marginal identity fix a setting $x$ and an outcome $a$, write $P=P_{a|x}$, choose three outcomes $Q_0,Q_1,Q_2$ of a second setting and three outcomes $R_0,R_1,R_2$ of the third, and let $v$ be the column of all words of length at most three in the seven letters $P,Q_0,Q_1,Q_2,R_0,R_1,R_2$ in which adjacent letters belong to different settings, listed by length and then lexicographically. It has $1+7+30+132=170$ entries.

\begin{proposition}[Exact certificate]\label{prop:certificate}
There are real symmetric positive definite matrices $Z$ of size $9$ and $W$ of size $106$ with entries in $\Q(c)$, and a rational $170\times106$ matrix $B$, such that the following hold in $\cA$.
\begin{enumerate}
\item With $G_s=p(s)^*Z\,p(s)=\sum_{i,j}Z_{ij}\,p_i(s)^*p_j(s)$ one has $\sum_{s}G_s=\1$.
\item $Z$ is invariant under the permutations of the nine amplitudes induced by permuting the three settings.
\item For every $(a|x)$, and with $\ell=B^{\T}v$,
\[
  M_{a|x}(G)-\etas P_{a|x}=\ell^*W\ell=\sum_{i,j}W_{ij}\,\ell_i^*\ell_j .
\]
\item Numbering the entries of $\ell$ from zero, $\ell_0=P-\1$, and the entries numbered $13,14,15,16,20,24$ are $PQP-\tfrac14\1$ for $Q=Q_0,Q_1,Q_2,R_0,R_1,R_2$ respectively.
\end{enumerate}
\end{proposition}

The matrices are given explicitly in the ancillary file \texttt{anc/certificate.json}. Appendix~\ref{app:replay} specifies the data format and the finite computations that establish (i)--(iv) and the two positivity statements; they involve exact arithmetic in $\Q(c)$ and outward-rounded interval arithmetic only. No assumption on ranks or relative position of the projections enters, because the identities are identities in $\cA$.

\begin{corollary}\label{cor:projective}
The number $\etas$ is feasible at level three. In particular every projective triple $P$ on a finite-dimensional space has the parent $G_s=p(s)^*Zp(s)$, evaluated at $P$, and it satisfies $M_{a|x}(G)\succeq\etas P_{a|x}$.
\end{corollary}
\begin{proof}
Each amplitude in \eqref{eq:amplitudes} has degree at most three, so $p(s)=C\,\mathbf w_3(s)$ for a real matrix $C$ independent of $s$, and $G_s=\mathbf w_3(s)^*X\mathbf w_3(s)$ with $X=C^{\T}ZC\succeq0$. Normalization is (i). Since $W$ is real positive definite, $W=\sum_kr_kr_k^{\T}$ for real vectors $r_k$, and then $\ell^*W\ell=\sum_kq_k^*q_k$ with $q_k=r_k^{\T}\ell$ of degree at most three. So (iii) exhibits each residual as a sum of squares of the required degree. The second statement follows by applying a representation.
\end{proof}

\subsection{A common dilation}
\begin{lemma}\label{lem:dilation}
Let $A$ be a triple on $H$. There are a finite-dimensional space $K$, an isometry $V\colon H\to K$ and a projective triple $P$ on $K$ such that $V^*P_{a|x}V=A_{a|x}$ for all $a,x$.
\end{lemma}
\begin{proof}
Let $K=H\otimes\C^4$ and $V\xi=\xi\otimes|0\rangle$. For each setting $x$ the map
\[
  W_x\xi=\sum_{a}A_{a|x}^{1/2}\xi\otimes|a\rangle
\]
is an isometry $H\to K$, because $\sum_aA_{a|x}=I$. The subspaces $VH$ and $W_xH$ have the same dimension, hence so do their orthogonal complements, and the unitary $W_xV^*\colon VH\to W_xH$ extends to a unitary $U_x$ of $K$ with $U_xV=W_x$. Put $P_{a|x}=U_x^*(I\otimes|a\rangle\langle a|)U_x$. For each $x$ these are orthogonal projections summing to $I$, and
\[
  V^*P_{a|x}V=W_x^*(I\otimes|a\rangle\langle a|)W_x=A_{a|x}^{1/2}A_{a|x}^{1/2}=A_{a|x}. \qedhere
\]
\end{proof}
The point is that one isometry $V$ serves all three settings; the three measurements are dilated on the same space, by different unitaries.

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.2} and of the first half of \texorpdfstring{Theorem~\ref{thm:hierarchy}}{Theorem 1.3}}
Let $A$ be a triple and take $K,V,P$ as in Lemma~\ref{lem:dilation}. By Corollary~\ref{cor:projective}, $\etag(P)\ge\etas$, and by Lemma~\ref{lem:compression}, $\etag(A)=\etag(V^*PV)\ge\etag(P)\ge\etas$. Together with Proposition~\ref{prop:example} this gives $\chig_3(4)=\etas$. By Corollary~\ref{cor:projective} and \eqref{eq:chain}, $\etas\le\chig_{3,3}(4)\le\chig_3(4)=\etas$. \qed

\section{A rational obstruction at level two}\label{sec:leveltwo}

We prove $\chig_{3,2}(4)\le b$ with $b=640371/10^6$. Suppose $\eta$ is feasible at level two, with positive semidefinite $X$ of size ten as in Definition~\ref{def:hierarchy}, and $\mathbf w=\mathbf w_2$. The elements $G_s=\mathbf w(s)^*X\mathbf w(s)$ form a parent with visibility $\eta$ in every representation of $\cA$. We evaluate in two representations.

\emph{The example.} Let $\pi$ be the triple of Section~\ref{sec:example} on $\C^8$, with normalized trace $\tau=\Tr/8$. Define real $10\times10$ matrices
\[
  D_{ik}=\sum_s\tau\bigl(w_i(s)^*w_k(s)\bigr),\qquad N_{ik}=\sum_s\tau\bigl(w_i(s)^*w_k(s)\,4S_s\bigr),
\]
where $w_i(s)$ are the entries of $\mathbf w(s)$ evaluated in $\pi$. Both are symmetric with integer entries; they are listed in Appendix~\ref{app:leveltwo}. Normalization of the parent gives $\sum_{i,k}X_{ik}D_{ik}=\tau(I)=1$. The computation in the proof of Lemma~\ref{lem:trace} gives $3\eta\le\sum_s\tau(S_sG_s)$, that is,
\[
  12\eta\le\sum_{i,k}X_{ik}N_{ik}.
\]

\emph{A deterministic triple.} Let $\pi_0$ be the one-dimensional representation with $P_{0|x}=1$ and $P_{a|x}=0$ for $a\ne0$, and let $E_{ik}=\sum_sw_i(s)^*w_k(s)$ evaluated in $\pi_0$. Normalization gives $\sum_{i,k}X_{ik}E_{ik}=1$. One finds that $E-D$ vanishes except for the six entries joining a two-letter word to its reverse, such as $(X_1X_2,X_2X_1)$, where it equals $3$.

\emph{Combination.} Let $r=167/600$ and
\[
  \mathcal H=12b\,D-N+r\,(E-D).
\]
For a positive semidefinite $X$ and a real symmetric positive definite $\mathcal H$ one has $\sum_{i,k}X_{ik}\mathcal H_{ik}=\Tr(X\mathcal H)\ge0$. Using the three displayed relations,
\[
  0\le\sum_{i,k}X_{ik}\mathcal H_{ik}=12b-\sum_{i,k}X_{ik}N_{ik}+r(1-1)\le12b-12\eta .
\]
Thus $\eta\le b$, provided $\mathcal H\succ0$. The term $r(E-D)$ contributes nothing for a normalized universal parent, but it changes the matrix; this is how the deterministic triple improves the bound obtainable from the example alone.

\begin{lemma}\label{lem:Hpos}
The rational matrix $\mathcal H$ is positive definite.
\end{lemma}
\begin{proof}
Let $\mathcal K=750000\,\mathcal H=5763339\,D-750000\,N+208750\,(E-D)$, an integer matrix, with leading principal minors $d_1,\dots,d_{10}$ and $d_0=1$. Fraction-free elimination (Appendix~\ref{app:leveltwo}) computes the $d_j$ exactly. The integer parts of $10^6d_j/(750000\,d_{j-1})$ are
\begin{gather*}
 299804928,\quad 24528426,\quad 22120641,\quad 17515700,\quad 3808398,\\
 679023,\quad 2420270,\quad 171,\quad 328,\quad 70 ,
\end{gather*}
and all $d_j$ are positive. Sylvester's criterion applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hierarchy}]
The first statement was proved in Section~\ref{sec:lower}. The argument above shows that every $\eta$ feasible at level two satisfies $\eta\le b$, so $\chig_{3,2}(4)\le b=0.640371<0.6465<\etas$. By \eqref{eq:chain} the level-one value is no larger.
\end{proof}

\begin{remark}
The argument uses only that $G_s$ is a level-two sum of squares with a Gram matrix independent of $s$, together with normalization and the operator inequalities \eqref{eq:visibility} in two representations. It does not use the sum-of-squares form of the marginal residuals. The requirement that $X$ be independent of $s$ is part of Definition~\ref{def:hierarchy}; it is also no loss of generality, since $\cA$ carries an action of the group of outcome relabellings, which is transitive on strings, and averaging a string-dependent family of Gram matrices over this group preserves feasibility.
\end{remark}

\section{Equality}\label{sec:equality}

\subsection{The dual program}
\begin{lemma}\label{lem:dual}
Let $A$ be a triple on $H$. Call $(C,Y)$ \emph{dual feasible} for $A$ if $C$ is Hermitian, $Y=(Y_{a|x})$ with $Y_{a|x}\succeq0$, and
\begin{equation}\label{eq:dual}
  C\succeq Y_{s_1|1}+Y_{s_2|2}+Y_{s_3|3}\ \ \text{for every string } s,\qquad \sum_{x,a}\Tr\bigl(Y_{a|x}A_{a|x}\bigr)=1 .
\end{equation}
\begin{enumerate}
\item If $G$ is a parent for $A$ with visibility $\eta$ and $(C,Y)$ is dual feasible, then
\begin{equation}\label{eq:gap}
 \Tr C-\eta=\sum_s\Tr\Bigl[\bigl(C-\textstyle\sum_xY_{s_x|x}\bigr)G_s\Bigr]+\sum_{x,a}\Tr\Bigl[Y_{a|x}\bigl(M_{a|x}(G)-\eta A_{a|x}\bigr)\Bigr]\ \ge0 .
\end{equation}
\item There is a dual feasible $(C,Y)$ with $\Tr C=\etag(A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Expand the right-hand side. Since $\sum_sG_s=I$, the first sum equals
\[
  \Tr C-\sum_{x,a}\Tr\bigl(Y_{a|x}M_{a|x}(G)\bigr),
\]
and the second equals $\sum_{x,a}\Tr(Y_{a|x}M_{a|x}(G))-\eta$ by the normalization in \eqref{eq:dual}. All traces are of products of two positive semidefinite operators, hence nonnegative.

(ii) The visibility is the value of the semidefinite program that maximizes $\eta\in\R$ over $(\eta,G)$ subject to $G_s\succeq0$, $\sum_sG_s=I$ and \eqref{eq:visibility}. Its Lagrangian, with multipliers $Y_{a|x}\succeq0$ for \eqref{eq:visibility} and a Hermitian $C$ for normalization, is
\[
 \Tr C+\eta\Bigl(1-\sum_{x,a}\Tr(Y_{a|x}A_{a|x})\Bigr)+\sum_s\Tr\Bigl[G_s\bigl(\textstyle\sum_xY_{s_x|x}-C\bigr)\Bigr],
\]
and its supremum over $\eta\in\R$ and $G_s\succeq0$ is finite exactly under \eqref{eq:dual}, where it equals $\Tr C$. So the dual program minimizes $\Tr C$ over dual feasible pairs. The primal program has the strictly feasible point $\eta=0$, $G_s=I/64$, for which $G_s\succ0$ and $M_{a|x}(G)=I/4\succ0$, and its value is finite. By the strong duality theorem for conic programs under Slater's condition \cite[Section~5.9]{BV}, the dual value equals the primal value and is attained.
\end{proof}

When the right-hand side of \eqref{eq:gap} vanishes, every summand vanishes. We use repeatedly that for positive semidefinite $S,T$ one has $\Tr(ST)=\|S^{1/2}T^{1/2}\|_{\mathrm{HS}}^2$, so $\Tr(ST)=0$ implies $ST=0$.

\subsection{The projective case}
\begin{proposition}\label{prop:projective-equality}
Let $P$ be a projective triple on $K$ and let $(C,Y)$ be dual feasible for $P$ with $\Tr C=\etas$. Put $T=\sum_aY_{a|1}$. Then:
\begin{enumerate}
\item $T=\sum_aY_{a|x}$ for $x=1,2,3$, $\ C=(1+c)T$, and $Y_{a|x}=TP_{a|x}=P_{a|x}T$ for all $a,x$;
\item $L=\ran T$ is nonzero and reduces every $P_{a|x}$;
\item the restriction of $P$ to $L$ is three-fold unbiased.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $G$ be the parent of Corollary~\ref{cor:projective}. It has visibility $\etas$, so the left-hand side of \eqref{eq:gap} is zero and
\begin{equation}\label{eq:slack}
 \bigl(C-\textstyle\sum_xY_{s_x|x}\bigr)G_s=0,\qquad \bigl(M_{a|x}(G)-\etas P_{a|x}\bigr)Y_{a|x}=0 .
\end{equation}

\emph{Step 1: contact relations.} Fix $(a|x)$, write $X=P_{a|x}$ and $Y=Y_{a|x}$. By Proposition~\ref{prop:certificate}(iii) the residual is $\ell^*W\ell$ with $W\succ0$, so $\ell^*W\ell\,\xi=0$ implies $\ip{\ell\xi}{W\ell\xi}=0$ and hence $\ell_j\xi=0$ for every $j$. By \eqref{eq:slack} this applies to every $\xi\in\ran Y$. Part (iv) of the certificate therefore gives
\begin{equation}\label{eq:contact}
  (I-X)Y=0,\qquad\bigl(XQX-\tfrac14I\bigr)Y=0
\end{equation}
for the six retained projections $Q$ of the other two settings. For the fourth outcome $Q'$ of either of those settings, completeness gives $XQ'X=X-\sum XQX$ over the three retained outcomes, so $XQ'XY=XY-\tfrac34Y=\tfrac14Y$ as well. Thus \eqref{eq:contact} holds for every projection $Q$ from a setting other than $x$. Taking adjoints, $Y=XY=YX$.

\emph{Step 2: the dual optimizer is $TP_{a|x}$.} Fix a string $s$ and write $X_i=P_{s_i|i}$, $Y_i=Y_{s_i|i}$. Since $Z\succ0$, the same argument as in Step 1 gives $\ker G_s=\bigcap_j\ker p_j(s)$, so $\ran G_s$ is spanned by the ranges of the $p_j(s)^*$. By \eqref{eq:slack}, for distinct $i,j,k$,
\begin{equation}\label{eq:slackf}
  (C-Y_i-Y_j-Y_k)\,f_i^*=0,\qquad f_i^*=\bigl[hI+c(X_j+X_k)+X_jX_k+X_kX_j\bigr]X_i .
\end{equation}
Keep $s_i$ fixed and sum \eqref{eq:slackf} over the sixteen values of $(s_j,s_k)$. Put $T_x=\sum_aY_{a|x}$ and
\[
  a_0=16h+8c+2,\qquad a_1=4h+5c+2 .
\]
By completeness $\sum_{s_j,s_k}f_i^*=a_0X_i$, which handles the terms with $C$ and with $Y_i$; for the latter recall $Y_iX_i=Y_i$. For the term with $Y_j$, sum first over $s_k$:
\[
 \sum_{s_k}Y_jf_i^*=Y_j\bigl[(4h+c)I+(4c+2)X_j\bigr]X_i=a_1Y_jX_i ,
\]
using $Y_jX_j=Y_j$; summing over $s_j$ gives $a_1T_jX_i$. The term with $Y_k$ is symmetric. Altogether
\begin{equation}\label{eq:E1}
  a_0\,CX_i=a_0\,Y_i+a_1\,(T_j+T_k)X_i .
\end{equation}
Summing over $s_i$ gives $a_0C=a_0T_i+a_1(T_j+T_k)$ for each $i$. Subtracting two of these equations, $(a_0-a_1)(T_i-T_j)=0$, and $a_0-a_1=12c^2+3c-3>0$. Hence $T_1=T_2=T_3=T$. The identity $8c^3=6c+1$ gives $2a_1=c\,a_0$, so $C=(1+c)T$, and \eqref{eq:E1} becomes $Y_i=(C-cT)X_i=TX_i$. Since $Y_i$ is Hermitian, $T$ commutes with every $P_{a|x}$. This proves (i). The normalization in \eqref{eq:dual} reads $\sum_{x,a}\Tr(TP_{a|x})=3\Tr T=1$, so $T\ne0$, and $L=\ran T$ reduces every $P_{a|x}$. This proves (ii).

\emph{Step 3: unbiasedness on $L$.} On $L$ the operator $T$ is invertible and commutes with all projections, so $\ran Y_{a|x}=P_{a|x}L$. By \eqref{eq:contact}, $XQX=\tfrac14I$ on $XL$ and therefore $XQX=\tfrac14X$ on $L$, for all projections $X,Q$ from different settings. This is \eqref{eq:pair}.

Now \eqref{eq:slackf} reads $T\,(\lambda I-S_s)f_i^*=0$ with $\lambda=1+c$. All operators involved preserve $L$, and $T$ is invertible there, so $(\lambda I-S_s)f_i^*=0$ on $L$. From now on all operators are restricted to $L$. Put $X=X_i$, $U=X_j+X_k$ and $R=X_jX_k+X_kX_j$. Using \eqref{eq:pair},
\[
  U^2=U+R,\qquad UR=R+\tfrac14U,\qquad XUX=\tfrac12X .
\]
Multiply $(\lambda I-S_s)f_i^*=0$ on the left by $X$. Since $X(\lambda I-X-U)=X(cI-U)$ and $c^2-h=\tfrac14$,
\[
 0=X(cI-U)(hI+cU+R)X=X\bigl(ch\,I-cU-R\bigr)X=\bigl(ch-\tfrac c2\bigr)X-XRX .
\]
Since $ch-\tfrac c2=c^3-\tfrac34c=\tfrac18$, this is \eqref{eq:tripleid}. It holds for each distinguished $i$ and each string. This proves (iii).
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:equality}}{Theorem 1.4}}
\emph{Necessity.} Let $\etag(A)=\etas$. By Lemma~\ref{lem:dual}(ii) there is a dual feasible $(C,Y)$ for $A$ with $\Tr C=\etas$. Take $K,V,P$ as in Lemma~\ref{lem:dilation} and put $C'=VCV^*$ and $Y'_{a|x}=VY_{a|x}V^*$. Then $C'-\sum_xY'_{s_x|x}=V(C-\sum_xY_{s_x|x})V^*\succeq0$ and $\Tr(Y'_{a|x}P_{a|x})=\Tr(Y_{a|x}V^*P_{a|x}V)=\Tr(Y_{a|x}A_{a|x})$, so $(C',Y')$ is dual feasible for $P$, with $\Tr C'=\etas$. By Proposition~\ref{prop:projective-equality} the subspace
\[
  L'=\ran\Bigl(\sum_aY'_{a|1}\Bigr)=\ran C'=V\ran C\subseteq VH
\]
is nonzero, reduces every $P_{a|x}$, and carries a three-fold unbiased restriction. Let $L=\ran C=V^*L'\subseteq H$. For $\xi\in L$ we have $P_{a|x}V\xi\in L'\subseteq VH$, hence
\[
  A_{a|x}\xi=V^*P_{a|x}V\xi\in L\qquad\text{and}\qquad VA_{a|x}\xi=P_{a|x}V\xi .
\]
So $L$ is invariant under the self-adjoint operators $A_{a|x}$, hence reducing, and $V$ restricts to a unitary $L\to L'$ that intertwines $A_{a|x}|_L$ with $P_{a|x}|_{L'}$. Thus $A|_L$ is a three-fold unbiased projective triple.

The containment $L'\subseteq VH$ is essential here. A three-fold unbiased block somewhere in the dilation space would say nothing about $A$; the block produced by the lifted dual optimizer lies inside the original space.

\emph{Sufficiency.} If $L$ reduces $A$ and $A|_L$ is three-fold unbiased, then $\etag(A)\le\etag(A|_L)\le\etas$ by Lemmas~\ref{lem:compression} and~\ref{lem:spectrum}, and $\etag(A)\ge\etas$ by Theorem~\ref{thm:main}.

\emph{Dimensions.} (i) is Lemma~\ref{lem:spectrum} with Proposition~\ref{prop:rankone}. For (ii), let $P$ be the triple of Section~\ref{sec:example} on $\C^8$ and let $A'$ be any triple on $\C^{d-8}$, for instance $A'_{0|x}=I$ and $A'_{a|x}=0$ otherwise; then $P\oplus A'$ has the reducing subspace $\C^8$ and so $\etag(P\oplus A')=\etas$ by sufficiency. For (iii), fix $d\le7$. The set of triples on $\C^d$ is compact and $\etag$ is continuous on it by Lemma~\ref{lem:continuity}, so its minimum is attained, at some $A$. If the minimum were $\etas$, then $A$ would have a reducing subspace of dimension at least $8$ by (i), which is impossible. \qed

\begin{remark}
For a triple with $\etag(A)=\etas$ the proof shows more: for \emph{every} optimal dual $(C,Y)$ of $A$, the range of $C$ is a reducing subspace carrying a three-fold unbiased block, $C$ is $(1+c)$ times an operator $T$ commuting with the block, and $Y_{a|x}=TA_{a|x}$.
\end{remark}

\section{Inequivalent minimizers in dimension eight}\label{sec:family}

Identify $\C^2$-valued $2\times2$ blocks with quaternions: $1=I$, $\mathbf i=i\sigma_z$, $\mathbf j=i\sigma_y$, $\mathbf k=i\sigma_x$, so that unit quaternions are unitaries, the adjoint is quaternion conjugation, and $q+q^*=2\re q$. Let $h$ be the Hadamard matrix of Section~\ref{sec:example} and $(E_0,E_1,E_2,E_3)=(1,\mathbf i,\mathbf j,\mathbf k)$. For $\alpha\in\R$ let
\[
  u=\cos\alpha+\mathbf j\sin\alpha,\qquad m_{ab}=\begin{cases}1,&a\in\{1,3\}\text{ and }b\in\{2,3\},\\0,&\text{otherwise.}\end{cases}
\]
Define isometries $\C^2\to\C^4\otimes\C^2$ by
\[
 V_a\xi=|a\rangle\otimes\xi,\qquad
 U_b\xi=\tfrac12\sum_eh_{eb}|e\rangle\otimes u^{m_{eb}}\xi,\qquad
 T_d\xi=\tfrac12\sum_eh_{ed}|e\rangle\otimes E_e\xi ,
\]
and let $A^{(\alpha)}$ consist of the projections $V_aV_a^*$, $U_bU_b^*$, $T_dT_d^*$. For $\alpha=0$ this is the example of Section~\ref{sec:example}, up to the choice of Clifford generators.

\begin{proposition}\label{prop:family}
For every $\alpha$, $A^{(\alpha)}$ is a three-fold unbiased projective triple on $\C^8$. Hence $\etag(A^{(\alpha)})=\etas$.
\end{proposition}
\begin{proof}
\emph{The second setting is a measurement.} We have $4U_b^*U_{b'}=\sum_eh_{eb}h_{eb'}u^{m_{eb'}-m_{eb}}$. If $b,b'$ are both in $\{0,1\}$ or both in $\{2,3\}$ the exponent vanishes and the sum is $4\delta_{bb'}$. If $b\in\{0,1\}$ and $b'\in\{2,3\}$ the sum is $\sum_{e\in\{0,2\}}h_{eb}h_{eb'}+u\sum_{e\in\{1,3\}}h_{eb}h_{eb'}$, and both partial sums vanish by inspection of $h$. So the $U_b$ have orthonormal ranges, which span $\C^8$ by dimension count.

\emph{Unbiasedness.} Fix a string $(a,b,d)$. Then $A_{12}=2V_a^*U_b=h_{ab}u^{m_{ab}}$ and $A_{13}=2V_a^*T_d=h_{ad}E_a$ are unit quaternions. For fixed $b$ put $F_e=u^{-m_{eb}}E_e$. Left multiplication by $u^{-1}$ maps $\mathbf i$ and $\mathbf k$ to an orthonormal pair in their span, so $(F_0,F_1,F_2,F_3)$ is an orthonormal basis of the quaternions for the real inner product $\re(p\,q^*)$. Now
\[
  A_{23}=2U_b^*T_d=\tfrac12\sum_eh_{eb}h_{ed}F_e
\]
is a signed sum of four orthonormal quaternions divided by two, hence a unit quaternion. By Lemma~\ref{lem:gram}(i), \eqref{eq:pair} holds. Furthermore
\[
 J=A_{12}A_{23}A_{31}=\tfrac12\sum_eh_{ab}h_{eb}h_{ed}h_{ad}\;u^{m_{ab}}F_eF_a^*\,u^{-m_{ab}},
\]
because $E_a^*=F_a^*u^{-m_{ab}}$. The term $e=a$ is $\tfrac12$. For $e\ne a$ the quaternion $F_eF_a^*$ has real part $\re(F_eF_a^*)=0$, and conjugation by $u^{m_{ab}}$ preserves real parts. Hence $\re J=\tfrac12$, that is, $J+J^*=I$, and \eqref{eq:tripleid} holds by Lemma~\ref{lem:gram}(ii). The visibility is $\etas$ by Lemma~\ref{lem:spectrum} and Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
For a projective triple $P$ let $\mathcal M(P)$ be the finite multiset of the numbers
\[
  \Tr\bigl(P_{a|x}P_{b|y}P_{e|x}P_{f|y}\bigr),\qquad x\ne y,\ a\ne e,\ b\ne f .
\]
It is invariant under simultaneous unitary conjugation and under relabellings of settings and of outcomes. For $A^{(\alpha)}$, with $x=1$, $y=2$ and $(a,b,e,f)=(1,2,0,0)$,
\[
 \Tr\bigl(V_1V_1^*U_2U_2^*V_0V_0^*U_0U_0^*\bigr)=\tfrac1{16}\Tr\bigl(h_{12}u\cdot h_{02}\cdot h_{00}\cdot h_{10}\bigr)=\tfrac1{16}\Tr u=\tfrac18\cos\alpha .
\]
If $A^{(\alpha)}$ and $A^{(\alpha')}$ are equivalent, then $\tfrac18\cos\alpha\in\mathcal M(A^{(\alpha')})$. Since $\cos$ is injective on $[0,\pi/2]$ and $\mathcal M(A^{(\alpha')})$ is finite, only finitely many $\alpha\in[0,\pi/2]$ are equivalent to a given $\alpha'$. So the interval meets uncountably many equivalence classes, and one representative from each gives uncountably many pairwise inequivalent minimizers, by Proposition~\ref{prop:family}.
\end{proof}

\begin{remark}
We do not know a classification of three-fold unbiased triples with four outcomes, even of rank two. By Theorem~\ref{thm:equality} such a classification would be a classification of the most incompatible triples of four-outcome measurements.
\end{remark}

\appendix

\section{The certificate and its verification}\label{app:replay}

The file \texttt{anc/certificate.json} contains three integer tables \texttt{z}, \texttt{w}, \texttt{b} with denominators
\[
  89060441849856,\qquad 1424967069597696,\qquad 8 .
\]
An entry $(n_0,n_1,n_2)$ of \texttt{z} or \texttt{w} with denominator $\Delta$ stands for $(n_0+n_1c+n_2c^2)/\Delta\in\Q(c)$; entries of \texttt{b} are integers over $8$. The tables have $81$, $11{,}236$ and $18{,}020$ entries. A short program (Python, standard library only, about half a minute) that performs all the checks below is available from the author; it is not part of this deposit. The checks are elementary, and are described completely so that they can be reimplemented independently.

\subsection*{A.1. Field arithmetic} Elements of $\Q(c)$ are rational triples; products are reduced with $c^3=\tfrac34c+\tfrac18$, which is the triple-angle identity $4c^3-3c=\cos(\pi/3)$.

\subsection*{A.2. Normalization, Proposition~\ref{prop:certificate}(i),(ii)} Expand $p^*Zp$ as a combination of words in three letters $X_1,X_2,X_3$ standing for one projection from each setting. Summation over all $64$ strings acts on a word as follows: a setting not occurring contributes a factor $4$; adjacent equal letters collapse; a letter occurring exactly once is removed by completeness; these two reductions are repeated until neither applies. After grouping, only the empty word survives, with coefficient $1$. Invariance of $Z$ under the six setting permutations is checked entrywise.

\subsection*{A.3. Marginal identity, Proposition~\ref{prop:certificate}(iii)} Fix the letter $P$ of the first setting and sum $p^*Zp$ over the sixteen choices of the other two outcomes, substituting $\1-Q_0-Q_1-Q_2$ and $\1-R_0-R_1-R_2$ for the fourth outcomes. Words are reduced by collapsing equal adjacent letters and deleting words with adjacent distinct letters of one setting. Subtract $\etas P$. Separately, form the $170\times170$ matrix $BWB^{\T}$ and expand $v^*(BWB^{\T})v$ in reduced words. Both expansions have exactly $6{,}638$ nonzero words and agree coefficient by coefficient in $\Q(c)$. Equality of the reduced expansions is equality in $\cA$; no linear-independence statement is needed. The identity for the other outcomes of the first setting follows by relabelling outcomes, since the formula for $G_s$ does not depend on the labels, and for the other settings by (ii).

\subsection*{A.4. Contact amplitudes, Proposition~\ref{prop:certificate}(iv)} Columns $0$, $13$, $14$, $15$, $16$, $20$ and $24$ of $B$ are compared with the coefficient vectors of $P-\1$ and $PQP-\tfrac14\1$.

\subsection*{A.5. Positivity} The root $2c\in(1,2)$ of $y^3-3y-1$ is enclosed between adjacent dyadic rationals of denominator $2^{384}$ by bisection with exact sign evaluation. All matrix entries are enclosed accordingly, and the recurrence of the $LDL^{\T}$ factorization is carried out in interval arithmetic with outward rounding at the same scale; the lower endpoint of every pivot is checked to be positive before it is used as a divisor. All nine pivots of $Z$ exceed $1.21547188\times10^{-4}$ and all $106$ pivots of $W$ exceed $2.9026417\times10^{-5}$. Hence both matrices are positive definite.

\subsection*{A.6. The example} In Gaussian-integer arithmetic the program checks that the triple of Section~\ref{sec:example} is projective and complete, and that for each of the $64$ strings the matrix $4S_s$ has characteristic polynomial
\[
  t^8-24t^7+216t^6-912t^5+1872t^4-1728t^3+576t^2=t^2\,(t^3-12t^2+36t-24)^2 ,
\]
computed by Newton's identities. With $t=4(1+u)$ the cubic factor is $64(u^3-\tfrac34u-\tfrac18)$, in agreement with Lemma~\ref{lem:spectrum}.

\subsection*{A.7. Level two} The program recomputes $D$, $N$ and $E$ from the example, forms $\mathcal K$ and repeats the elimination of Lemma~\ref{lem:Hpos}.

\subsection*{A.8. Fingerprint} To identify the data independently of the JSON encoding, write for each table in the order \texttt{z}, \texttt{w}, \texttt{b} its name, its denominator, and one line per row containing the signed decimal integers of the row separated by commas (triples flattened), with a line feed after every line. The SHA-256 digest of this ASCII text is
\begin{center}
{\small\ttfamily 0843e15b0298afd965a8197c225d7dd645e6c04aab56efef00ab47199c5d8317}.
\end{center}

The program verifies finite assertions only. The dilation, hierarchy, duality and reducing-subspace arguments are proved in the text.

\section{The level-two matrices}\label{app:leveltwo}

Rows and columns follow the order of $\mathbf w_2$ with $(X_1,X_2,X_3)=(P,Q,R)$:
\[
  \1,\ P,\ Q,\ R,\ PQ,\ PR,\ QP,\ QR,\ RP,\ RQ .
\]
{\small
\[
D=\begin{pmatrix}
64&16&16&16&4&4&4&4&4&4\\
16&16&4&4&4&4&4&1&4&1\\
16&4&16&4&4&1&4&4&1&4\\
16&4&4&16&1&4&1&4&4&4\\
4&4&4&1&4&1&1&1&1&1\\
4&4&1&4&1&4&1&1&1&1\\
4&4&4&1&1&1&4&1&1&1\\
4&1&4&4&1&1&1&4&1&1\\
4&4&1&4&1&1&1&1&4&1\\
4&1&4&4&1&1&1&1&1&4
\end{pmatrix},
\]
\[
N=\begin{pmatrix}
192&96&96&96&36&36&36&36&36&36\\
96&96&36&36&36&36&24&12&24&12\\
96&36&96&36&24&12&36&36&12&24\\
96&36&36&96&12&24&12&24&36&36\\
36&36&24&12&24&12&9&9&9&6\\
36&36&12&24&12&24&9&6&9&9\\
36&24&36&12&9&9&24&12&6&9\\
36&12&36&24&9&6&12&24&9&9\\
36&24&12&36&9&9&6&9&24&12\\
36&12&24&36&6&9&9&9&12&24
\end{pmatrix}.
\]
}
The matrix $E$ equals $D$ except that the entries in positions $(5,7)$, $(6,9)$, $(8,10)$ and their transposes are $4$ instead of $1$. For instance $D_{11}=\sum_s\tau(I)=64$, $D_{12}=\sum_s\tau(P_{s_1|1})=16\cdot\tau(I)=16$, and $N_{11}=\sum_s\tau(4S_s)=64\cdot4\cdot\tfrac34=192$.

\emph{Fraction-free elimination.} Start with $\mathcal A=\mathcal K$ and $\rho=1$. At step $i$ record $t=\mathcal A_{ii}$, replace every $\mathcal A_{jk}$ with $j,k>i$ by $(t\mathcal A_{jk}-\mathcal A_{ji}\mathcal A_{ik})/\rho$, and then set $\rho=t$. All divisions are exact, and the successive values of $t$ are the leading principal minors $d_1,\dots,d_{10}$ of $\mathcal K$ (Bareiss). The last one is
\begin{center}
{\small\ttfamily 3999113581087521308226088383034079634825358848149623296}.
\end{center}

\section*{Declarations}

\subsection*{Authorship and the use of AI}
This work was carried out with substantial assistance from AI systems (large language models). They were used to search for the certificate, to derive and check the arguments, to write the verification program, and to draft the text. The author is responsible for the content of the paper.

\subsection*{Licence}
The text is released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\subsection*{Data and code}
All data needed to check the finite assertions are in the ancillary directory \texttt{anc} of the source: the certificate tables \texttt{certificate.json}. The verification program is available from the author. The data are identified by the fingerprint in Appendix~\ref{app:replay}.

\subsection*{Competing interests}
The author declares none.

\end{document}